\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[letterpaper,hmargin=1in,top=.86in,bottom=.93in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{174E83}
\usepackage[colorlinks,allcolors=linkblue,breaklinks=true]{hyperref}
\hypersetup{pdftitle={One of beta(6), beta(8), ..., beta(38) is irrational},pdfauthor={twinheterodox}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\title{\LARGE\bfseries One of \(\beta(6),\beta(8),\ldots,\beta(38)\) is irrational}
\author{twinheterodox\\[-1pt]\small Prepared with Codex}
\date{December 10, 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove that at least one of the seventeen Dirichlet beta values \(\beta(6),\beta(8),\ldots,\beta(38)\) is irrational. Our previous interval starting at 6 contained thirty-one values and ended at 66~\cite{Two}. Krisman's theorem for the interval from 4 to 22~\cite{Krisman} leaves open whether \(\beta(4)\) is its only irrational member. A second proof, using a single linear form, gives the weaker conclusion that one of \(\beta(6),\beta(8),\ldots,\beta(54)\) is irrational.
\end{abstract}

\section{An irrational value beyond \texorpdfstring{\(\beta(4)\)}{beta(4)}}
The Dirichlet beta function is given for \(s>0\) by
\[
 \beta(s)=1-\frac{1}{3^s}+\frac{1}{5^s}-\frac{1}{7^s}+\cdots.
\]
Its first positive even value, \(\beta(2)\), is Catalan's constant. Rivoal and Zudilin proved that infinitely many even beta values are irrational and that at least one of the seven values from \(\beta(2)\) through \(\beta(14)\) is irrational~\cite{RZ}. Zudilin reduced the upper endpoint to 12~\cite{Z}, and Lai and Zhou to 10~\cite[Theorem~6.1]{LZ}. OpenAI has since proved that Catalan's constant itself is irrational~\cite[Theorem~1.1]{Catalan}. What can one guarantee after discarding both \(\beta(2)\) and \(\beta(4)\)?

Krisman proved that one of \(\beta(4),\beta(6),\ldots,\beta(22)\) is irrational~\cite{Krisman}. That conclusion allows \(\beta(4)\) alone to account for his interval. For a list starting at \(\beta(6)\), our previous upper endpoint was 66~\cite{Two,Uniform}. We reduce the list from thirty-one candidates to seventeen.

\begin{theorem}\label{thm:main}
At least one of \(\beta(6),\beta(8),\ldots,\beta(38)\) is irrational.
\end{theorem}

Thus at least two indices in \(\{2,6,8,\ldots,38\}\) give irrational beta values. One is 2. Which of the seventeen higher indices works remains open.

Four differentiations turn \((x-\xi)^{-2}\) into \(120(x-\xi)^{-6}\). Alternating summation at half-integer distances then produces \(\beta(6)\). A pole of order four similarly gives \(\beta(8)\), and reflection cancels the odd orders. Rivoal used this shift by differentiation to remove \(\zeta(3)\) from odd zeta forms~\cite[\S2, Lemma~1]{Rivoal}.

With a single linear form we reach \(\beta(54)\) (Appendix~\ref{sec:single}). To remove eight more candidates, we use Davidson's determinant method for odd zeta values~\cite[\S\S2.5--2.6]{Davidson}, adapted by Krisman to alternating sums and half-integer poles~\cite{Krisman}.

Why does a determinant help? Group the poles whose squares have the same nonzero residue modulo a large odd prime \(p\). Expanding about that residue gives one power of \(p\) per degree. A nonzero two-row minor from this class needs distinct degrees in its rows and in its columns. Even \(0,1\) on each side gives two extra powers of \(p\). If all seventeen values were rational, these gains would force a nonzero determinant to have larger absolute value than its contour integral allows.

\section{A determinant involving only the values starting at six}
\label{sec:beta-determinant}

The proof compares two estimates for the same nonzero determinant.  If all
seventeen values in Theorem~\ref{thm:main} were rational, estimates for its
prime denominators would prevent it from being too small.  A contour
integral gives a smaller upper bound.  Nonvanishing is essential: estimates
of either kind alone would say nothing about a zero determinant.
The proof uses partial fractions, finite-dimensional linear algebra,
prime valuations and contour integration.  We state the one imported
Hankel extension result in the form needed below.

We adapt the alternating Pearson--Hankel construction of
Krisman~\cite[Sections~2--5]{Krisman}, which in turn adapts Davidson's
determinant method~\cite[Section~2.5]{Davidson}.  Our changes are a fourth
derivative, integer zeros of order five, and a new parameter certificate.
Differentiating four times shifts a pole of order $l$ to a beta value of
order $l+4$. Reflection leaves only even $l$, so pole orders from $2$ to
$34$ give the endpoints $\beta(6)$ and $\beta(38)$.
Zeros of order five make the same derivative vanish
at every integer needed in the denominator argument.  Their cost at the
prime $2$ will be kept explicitly.

\subsection{Parameters and the linear functional}

Throughout the proof $n$ is a positive integer.  Put
\begin{equation}
 M=b=1000n,\qquad q=34,\qquad h=4,\qquad t=5,\qquad
 a_i=A_i n.                                                  \label{eq:beta-scale}
\end{equation}
The $a_i$ set the widths of the $34$ blocks of half-integer poles.
We choose these widths and the matrix size $N'=(47/10)M$ to make the
arithmetic lower bound exceed the contour upper bound. We take
\begin{equation}
\begin{split}
 (A_i)_{i=1}^{34}={}&(557^{[7]},556^{[7]},555^{[2]},554,550,545,538,531,\\
                  &\quad524,518,512,508,504,499,495,489,481,472,462,453,443).
\end{split}                                                  \label{eq:beta-profile}
\end{equation}
Here a superscript in square brackets denotes repetition, not a power.
In particular $\sum_i A_i=17979$.  We shall use
\begin{equation}
 \omega=\sum_i a_i-5b=12979n,\qquad
 C=\frac{47}{10},\qquad N'=CM=4700n,\qquad K=N'-10.
 \label{eq:beta-sizes}
\end{equation}
The role of $N'$ is the size of an available moment matrix; $K$ is the
size of a minor that the nonvanishing argument will guarantee.

Define the polynomials and rational weight
\begin{align}
 D_b(x)&=\prod_{j=-b}^{b}(x+j),&
 D_a^{\flat}(x)&=\prod_{j=0}^{a-1}\bigl(x^2-(j+\tfrac12)^2\bigr),\nonumber\\
 \mathcal N&=\frac{\prod_{i=1}^{34}(2a_i)!}{((2b+1)!)^5},&
 w(x)&=\mathcal N\frac{D_b(x)^5}{\prod_{i=1}^{34}D_{a_i}^{\flat}(x)}.
 \label{eq:beta-weight}
\end{align}
Thus $w$ is odd, its poles are half-integers, and its integer zeros have
order five.  For a polynomial $P\in\mathbb C[Y]$ in the range
$\deg P\leq 2N'-2$, set
\begin{equation}
 R_P(x)=w(x)P(x^2),\qquad
 \mathcal L(P)=\sum_{m>b}(-1)^m[u^4]R_P(m+u).
 \label{eq:beta-functional}
\end{equation}
The notation $[u^4]$ means the coefficient of $u^4$, or the fourth
derivative divided by $4!$.  The degree at infinity satisfies
\begin{equation}
 \deg R_P\leq 5-2\omega+4N'-4=1-7158n.
 \label{eq:beta-range}
\end{equation}
Consequently the partial fractions and all differentiated sums used
below converge absolutely.

Let $\theta_{x_0,l}(P)$ be the coefficient of $(x-x_0)^{-l}$ in the
Laurent expansion of $R_P$ at a pole $x_0=c+\tfrac12$.  Orders $l>34$
give zero coefficients.  Define
\begin{align}
 c_s(P)&=2^s\binom{s-1}{4}
       \sum_{x_0=c+1/2}(-1)^{c+1}\theta_{x_0,s-4}(P),
                   &&s=6,8,\ldots,38,                        \label{eq:beta-coefficients}\\
 r(P)&=-\sum_{x_0=c+1/2}\sum_{l=1}^{34}\binom{l+3}{4}
    \theta_{x_0,l}(P)
    \sum_{c<m\leq b}\frac{(-1)^m}{(m-x_0)^{l+4}}.             \label{eq:beta-rational-part}
\end{align}
All pole sums are finite.  These formulas also define $r$ and $c_s$
outside the convergent range, although the identity with $\mathcal L$
below is asserted only in that range.

\begin{lemma}
For $\deg P\leq2N'-2$,
\begin{equation}
 \mathcal L(P)=r(P)+\sum_{s=6,8,\ldots,38}c_s(P)\beta(s).
 \label{eq:beta-linear-form}
\end{equation}
For rational $P$ all its coefficients on the right are rational.
Moreover, for every integer $m$ with $|m|\leq b$,
\begin{equation}
 \sum_{x_0,l}\binom{l+3}{4}\theta_{x_0,l}(P)
                  (m-x_0)^{-l-4}=0.
 \label{eq:beta-zero-identity}
\end{equation}
\end{lemma}

\begin{proof}
The fourth Taylor coefficient of $(m+u-x_0)^{-l}$ is
$\binom{l+3}{4}(m-x_0)^{-l-4}$.  For $s=l+4$ its alternating tail is
\[
 \sum_{m>b}\frac{(-1)^m}{(m-c-1/2)^s}
 =(-1)^{c+1}2^s\beta(s)
       -\sum_{c<m\leq b}\frac{(-1)^m}{(m-c-1/2)^s}.
\]
Since $R_P$ is odd,
$\theta_{-x_0,l}=(-1)^{l+1}\theta_{x_0,l}$; the character sign also
changes at the opposite pole.  The coefficient of $\beta(l+4)$ therefore
vanishes for odd $l$.  For example, $l=1$ would produce $\beta(5)$ but
cancels, while $l=2$ produces $\beta(6)$.  This proves
\eqref{eq:beta-linear-form}.  Finally $R_P$ has a zero of order at least
five at each $|m|\leq b$, so its fourth Taylor coefficient there is zero.
This is \eqref{eq:beta-zero-identity}.
\end{proof}

Use the half-integer binomial basis
\begin{equation}
 \widehat E_j(Y)=\frac{\prod_{v=0}^{j-1}(Y-(v+\tfrac12)^2)}{(2j)!},
 \qquad
 \mathcal H=\bigl(\mathcal L(\widehat E_i\widehat E_j)\bigr)_{0\leq i,j<N'}.
 \label{eq:beta-matrix}
\end{equation}
The empty product is one.  Its factorial denominator will be compensated
by the consecutive factors in the prime estimates.  The next section
proves that $\mathcal H$ has a nonzero $K\times K$ minor.  The prime and
contour estimates will hold uniformly for every such minor.

\section{Why the moment matrix has rank at least \texorpdfstring{$N'-10$}{N'-10}}
\label{sec:beta-nonvanishing}

We prove the rank bound even if arbitrary complex numbers replace the
seventeen beta values in $\mathcal H$. If its rank were at most $N'-11$,
its first twenty moments would agree with those of a functional supported
at finitely many points and satisfying a discrete integration identity.
We show that the first twenty moments of every such functional lie in the
span of the seventeen beta-coefficient vectors, whereas the rational
term $r$ supplies an eighteenth independent vector.

\subsection{The alternating Pearson identity}

For this subsection use $z=2x$ and $X=z^2=4Y$.  Define
\begin{equation}
 B(z)=z(z+1)(z+2b+2)^5\prod_{i=1}^{34}(z-2a_i+1),\qquad
 (\mathcal Dp)(z^2)=
 \frac{B(z)p((z+1)^2)-B(-z)p((z-1)^2)}{z}.
 \label{eq:beta-pearson}
\end{equation}
The quotient is even in $z$, so it is a polynomial in $X$.  Since
$\deg B=41$, we have
\begin{equation}
 \mathcal D(X^j)=2X^{j+d}+\text{terms of lower degree},\qquad d=20.
 \label{eq:beta-degree-shift}
\end{equation}
For $T(x)=w(x)B(-2x)p((2x-1)^2)/(2x)$, direct comparison of the factors
in $w(x+1)/w(x)$ gives
\begin{equation}
 w(x)(\mathcal Dp)(4x^2)=-T(x+1)-T(x).
 \label{eq:beta-pearson-telescope}
\end{equation}
This is the alternating version of Davidson's Pearson identity; the
sum on the right, rather than a difference, is the adaptation in
\cite[Lemma~3.1]{Krisman}.

\begin{lemma}
Each $c_s$ annihilates $Y\mapsto(\mathcal Dp)(4Y)$.  Whenever that
polynomial is in the range of \eqref{eq:beta-functional}, so do
$\mathcal L$ and $r$.
\end{lemma}
\begin{proof}
Translation by one changes the sign in the Laurent character sum
\eqref{eq:beta-coefficients}, so the two terms in
\eqref{eq:beta-pearson-telescope} cancel there.  This argument uses only
finitely many Laurent coefficients.  In the convergent alternating sum,
\eqref{eq:beta-pearson-telescope} telescopes to
$(-1)^b[u^4]T(b+1+u)$.  The factor $(z+2b+2)^5$ gives $T$ a zero of
order five at $b+1$.  The endpoint term is thus zero, proving the
assertion for $\mathcal L$, and then for $r$ by
\eqref{eq:beta-linear-form}.
\end{proof}

\subsection{The finite solutions have dimension at most seventeen}

A linear functional $U$ on $\mathbb C[z]$ is called finite if some
nonzero polynomial $g$ satisfies $U(gf)=0$ for every polynomial $f$.
Equivalently, $U$ is a finite sum of evaluations and derivatives at
finitely many points.  We call it a finite Pearson solution if also
\begin{equation}
 U(f(-z))=-U(f(z)),\qquad U\bigl(B(z)p((z+1)^2)\bigr)=0
 \quad(f\in\mathbb C[z],\ p\in\mathbb C[X]).
 \label{eq:beta-finite-pearson}
\end{equation}
Oddness gives $U(P(z^2))=0$.  To retain the odd moments, associate to
$U$ the functional on $\mathbb C[X]$ given by $P\mapsto U(zP(z^2))$.
Its value at $X^j$ is $U(z^{2j+1})$.

\begin{lemma}\label{lem:beta-finite-dimension}
The finite Pearson solutions form a vector space of dimension at most
$17$.  Each functional $X^j\mapsto c_s((4Y)^j)$ is induced by a finite
Pearson solution.
\end{lemma}
\begin{proof}
We give the finite-jet argument of \cite[Proposition~3.2]{Krisman},
checking the changed multiplicity at the negative even root.
Write the part of $U$ at a point $s$ as $f\mapsto\lambda_s(f(s+u))$,
where $\lambda_s$ kills a sufficiently high power of $u$.
The two conditions in \eqref{eq:beta-finite-pearson} say that $U$ is
odd under $z\mapsto-z$ and $BU$ is odd under $z\mapsto-2-z$.
Locally they give
\begin{equation}
 \lambda_{-s}(g(-u))=-\lambda_s(g(u)),\qquad
 \lambda_{s+2}\bigl(B(-2-s-u)g(u)\bigr)
       =\lambda_s\bigl(B(s+u)g(u)\bigr).
 \label{eq:beta-jet-transport}
\end{equation}
Consequently each finite support chain has step two, its top is a root
of $B$, and the negative of its bottom is a root of $B$.
The even roots are $0,-2b-2$, so the only possible even chain is
$\{0\}$.  The simple root at zero leaves only an evaluation there,
which oddness kills.  In particular increasing the multiplicity at
$-2b-2$ from three to five creates no new chain.

Every odd chain passes through $1$ or $-1$.  For odd $s\geq1$,
$B(-2-s)\ne0$, so \eqref{eq:beta-jet-transport} and reflection determine
all jets from $\lambda_1$.  Continuing past the last positive root
shows that $\lambda_1$ kills $u^{34}$: the product of the factors
$B(s+u)$ along the positive odd positions has exactly one zero for each
of the $34$ pole blocks.  Finally the reflection about $-1$ fixes that
point.  Since $B(-1-u)=uW(u)$ with $W(0)\ne0$, the functional
$\Psi(g)=\lambda_1(B(-1-u)g(u))$ is odd.  It is determined by its
values on $u,u^3,\ldots,u^{31}$, at most $16$ numbers.  Multiplication
by $uW(u)$ determines $\lambda_1$ on $u\mathbb C[u]$; its value on $1$
adds at most one parameter.  This proves the dimension bound.

For the second assertion define $U_s(f)=c_s(P_f)$, where
$P_f(z^2/4)=(f(z)-f(-z))/(2z)$.  It is odd and finite because the
Laurent coefficients depend on finitely many pole jets.  For
$f=B(z)p((z+1)^2)$ one has $P_f(Y)=\tfrac12(\mathcal Dp)(4Y)$, so
the preceding lemma proves its Pearson condition.  For $f=zP(z^2)$ we
have $P_f(Y)=P(4Y)$, so $U_s$ induces $P\mapsto c_s(P(4Y))$.
\end{proof}

\subsection{An exact seed, and transport to all our parameters}

For a functional $L$ write its initial vector as
$(L((4Y)^j))_{0\leq j<20}$.  We claim that the eighteen vectors belonging
to $r,c_6,c_8,\ldots,c_{38}$ are independent.  The following computation
and transport argument establish this without knowing any beta value.

At $b=a_1=\cdots=a_{34}=1$, a common nonzero factor in the weight may
be discarded, leaving $w(x)=W(2x)$ with
\[
 W(z)=\frac{z^5(z^2-4)^5}{(z^2-1)^{34}}.
\]
For column $j$, multiply by $z^{2j}$.  Its Laurent coefficient of order
$l$ at $z=1$ is
\begin{equation}
 \theta_l=[v^{34-l}]
 \frac{(1+v)^{5+2j}(v-1)^5(v+3)^5}{(v+2)^{34}}.
 \label{eq:beta-seed-expansion}
\end{equation}
The rational row and the row corresponding to even $l$ are respectively
\begin{equation}
 16\sum_{l=1}^{34}(-1)^l\binom{l+3}{4}\theta_l,
 \qquad -32\binom{l+3}{4}\theta_l.                            \label{eq:beta-seed-rows}
\end{equation}
For clarity, the unsimplified rational row is
\[
 16\sum_{l=1}^{34}\binom{l+3}{4}\theta_l
       \left(1+(-1)^l-\frac{(-1)^l}{3^{l+4}}\right).
\]
Subtracting the zero identity at $x=1$ gives
\eqref{eq:beta-seed-rows}.  This provides a second way to check the
finite correction, which must not be omitted when testing independence.
All entries are rational with denominators powers of two.  The determinant
of the first eighteen columns is $91480286$ modulo $1000000007$ and
$876815219$ modulo $1000000009$.  Either nonzero residue proves rank
eighteen over $\mathbb Q$.  The exact matrix and this calculation are
provided in \texttt{checks/seed-certificates.json} and
\texttt{checks/check\_seed.py}; paths in this section start at the
paper project's root directory.

To transport independence, note that each row kills $\mathcal D1$,
whose degree is $20$.  Its moment of degree $20$ is therefore determined
by its first twenty moments.  Multiplying the weight by $x^2-y_0$
acts, up to a common nonzero scalar, by multiplication by $X-4y_0$
on $\mathbb C[X]/(\mathcal D1)$.  This map is invertible precisely
when $(\mathcal D1)(4y_0)\ne0$.  This is Davidson's endpoint transport,
in the form used in \cite[Lemma~3.4]{Krisman}.

Increasing $a_i$ from $a-1$ to $a\geq2$ is checked with the larger
pole block: at $z=2a-1$, $B(z)=0$ but $B(-z)\ne0$.  The latter fact
uses $a\geq2$ and $a\leq b$; the possibly vanishing factors are
$2-2a$, $2b+3-2a$ and $2-2a-2a_j$, all nonzero.  The map is therefore
invertible in either direction.

Increasing $b$ to $b+1$ requires five multiplications by
$x^2-(b+1)^2$.  At the intermediate weight with $j$ such factors,
$0\leq j\leq5$, replace $(z+2b+2)^5$ in $B$ by
\[
 (z+2b+2)^{5-j}(z+2b+4)^j.
\]
For $j<5$ its value at $-2b-2$ is zero and its value at $2b+2$ is
nonzero.  All five transport maps are invertible.  The boundary term
at $b+1$ still vanishes to order five: $j$ orders come from the weight
and $5-j$ from the Pearson factor.  After the fifth step the summand at
$b+1$ vanishes, so the lower limit in the alternating sum may advance.

Starting from the seed, alternate one $b$-step and the $34$ $a$-steps
to reach $(1000n;1000n,\ldots,1000n)$, then lower the $a_i$ to $A_i n$.
The moment range needs checking along this path.  At the first $b$-step
the intermediate weights have degree $5-58+2j$; after multiplying by
$X^{20}$ their degrees are $-13+2j\leq-3$.  Later uniform stages have
more decay.  On the final lowering path $\omega\geq12979n$, which is
also sufficient.  Thus every transport used above is within the
convergent range, and the eighteen initial vectors remain independent.

By Lemma~\ref{lem:beta-finite-dimension}, the initial vectors of the
functionals induced by finite Pearson solutions form a space of
dimension at most $17$.  The seventeen independent vectors for
$c_6,\ldots,c_{38}$ belong to this space, so they form a basis.  In particular
\begin{equation}
 r+\sum_s\gamma_s c_s\quad\hbox{has its initial vector outside that span}
 \qquad(\gamma_s\in\mathbb C).
 \label{eq:beta-outside-span}
\end{equation}

\subsection{From a rank defect to an impossible finite solution}

We use the following precise form of the truncated Hankel extension
lemma~\cite[Lemma~2.9]{Davidson}; its apolar-ideal input is the binary
complete-intersection theorem in \cite[Proposition~1.7]{BS}.

\begin{lemma}[Truncated Hankel extension]\label{lem:beta-extension}
Let $\ell$ be a nonzero functional on $\mathbb C[X]_{\leq2m}$ whose
Hankel matrix $(\ell(X^{i+j}))_{0\leq i,j\leq m}$ has rank
$\rho\leq m$.  There are a nonzero polynomial $p$ of degree
$s\leq\rho$ and a functional $\widetilde\ell$ on $\mathbb C[X]$
such that $\widetilde\ell(pf)=0$ for all $f$, and
$\widetilde\ell=\ell$ through degree $2m-\rho+s$.
\end{lemma}

In the apolar proof, the first homogeneous generator has degree $\rho$;
dehomogenizing it gives $p$, with possible degree drop to $s$ and exactly
the stated range of agreement.  The pure powers excluded from the
nontrivial complete-intersection statement have elementary extensions:
evaluation at a finite point satisfies a degree-one recurrence; a pure
power at infinity has only its last moment nonzero and agrees with the
zero extension through degree $2m-1$.  The latter is the case $s=0$.

\begin{proposition}\label{prop:beta-nonzero-minor}
For every $n\geq1$, the matrix $\mathcal H$ has rank at least $K=N'-10$.
The same assertion holds when the seventeen beta values in its entries
are replaced by arbitrary complex numbers.
\end{proposition}

\begin{proof}
Put $m=N'-1$ and let
$\ell(X^j)=(r+\sum_s\gamma_s c_s)((4Y)^j)$ through degree $2m$.
It kills $\mathcal D(X^k)$ whenever $k+20\leq2m$.
Suppose its Hankel rank were $\rho\leq m-10$.  Apply
Lemma~\ref{lem:beta-extension}.  Its agreement range contains the first
twenty moments, so $s=0$ would contradict
\eqref{eq:beta-outside-span}; hence $s>0$.

Define $U(f)=\widetilde\ell(P)$ by
$P(z^2)=(f(z)-f(-z))/(2z)$.  This odd functional is killed by $p(z^2)$
and factors through the $2s$-dimensional algebra
$\mathbb C[z]/(p(z^2))$.  For $0\leq k<2s$,
\[
 k+20\leq2s-1+20\leq2m-\rho+s,
 \qquad\text{since }\rho+s\leq2m-20.
\]
Thus $U(B(z)(z+1)^{2k})=\tfrac12\ell(\mathcal D X^k)=0$.
Cayley--Hamilton for multiplication by $(z+1)^2$ in that finite algebra
extends the vanishing to every $k$.  This finite Pearson solution induces
$\widetilde\ell$, whose initial vector is excluded by
\eqref{eq:beta-outside-span}.  This contradiction gives rank
at least $m+1-10=K$.  Changing from $(4Y)^j$ to $\widehat E_j$ is an
invertible triangular basis change and preserves rank.
\end{proof}

Choose a nonzero minor
\begin{equation}
 \Delta_n=\det\bigl(\mathcal L(\widehat E_i\widehat E_j)\bigr)_{i\in I,j\in J},
 \qquad |I|=|J|=K.
 \label{eq:beta-chosen-minor}
\end{equation}
The sets $I,J$ may depend on $n$.  The following estimates hold for
all choices of them, so no compatibility between different $n$ is needed.

\section{The arithmetic lower bound}
\label{sec:beta-arithmetic}

Assume now that $\beta(6),\beta(8),\ldots,\beta(38)$ are rational, and
choose a fixed positive integer $Q$ clearing their denominators.  Then
$\Delta_n\in\mathbb Q\setminus\{0\}$.  Write $v_p$ for the valuation
with $v_p(p)=1$.  The identity to which our estimates will apply is
\begin{equation}
 \log|\Delta_n|=\sum_p v_p(\Delta_n)\log p.
 \label{eq:beta-product-formula}
\end{equation}
The factorials in \eqref{eq:beta-weight} compensate most pole
denominators.  For the large odd primes we can do better than bounding
individual entries: distinct row and column degrees supply extra
divisibility in each minor.  Small primes and $2$ require separate
estimates.  This organization and the local dual bound below follow
\cite[Section~4]{Krisman}, with the derivative losses checked here.

\subsection{Large odd primes: grouping poles by their squared residue}

Put $\varepsilon=1/500$ and $X_n=10M$.  Take an odd prime
$p>\varepsilon M$, with $n$ large enough that $p^2>X_n$ and $p\nmid Q$.
A nonzero class is a pair $\rho=\{r,-r\}$ in $\mathbb F_p$.
Choose one of its residues $r$ and set
\begin{align}
 Z_\rho&=\#\{m\in\mathbb Z:|m|\leq b,\ m\equiv r\pmod p\},\nonumber\\
 \Pi_\rho&=\sum_{i=1}^{34}
   \#\{x_0\in\tfrac12+\mathbb Z:|x_0|<a_i,\ x_0\equiv r\pmod p\},\nonumber\\
 \nu_p&=v_p(\mathcal N)
       =\sum_i\left\lfloor\frac{2a_i}{p}\right\rfloor
            -5\left\lfloor\frac{2b+1}{p}\right\rfloor,
 &\lambda_\rho&=\nu_p+5Z_\rho-\Pi_\rho.                    \label{eq:beta-class-data}
\end{align}
The choices $r$ and $-r$ give the same numbers.  A node means a distinct
pole $x_0\equiv r$, representing the pair $\pm x_0$ and hence the one
squared node $x_0^2$.  A class is good if it has at most one node and bad
otherwise.  The residue zero is treated separately.

Put $\vartheta_{x_0,l}=\binom{l+3}{4}\theta_{x_0,l}$ and let
$\gamma_s=\beta(s)$ for the even orders under consideration, with
$\gamma_s=0$ for odd $s$.  Equations~\eqref{eq:beta-coefficients} and
\eqref{eq:beta-rational-part} write the functional as
\begin{equation}
 \mathcal L(P)=\sum_{x_0,l}\vartheta_{x_0,l}(P)W^0_{x_0,l},\qquad
 W^0_{x_0,l}=(-1)^{c+1}2^{l+4}\gamma_{l+4}
       -\sum_{c<m\leq b}(-1)^m(m-x_0)^{-l-4}.
 \label{eq:beta-tail-weights}
\end{equation}
The only singular terms at $p$ in a finite tail have $m\equiv x_0$.
If $x_0$ is the sole node in its class, the zero identity
\eqref{eq:beta-zero-identity} replaces the entire contribution of that
pole at $m$ by contributions from all other poles.  Their denominators
are units: no other pole is congruent to $m$, and the opposite residue
is distinct because $p$ is odd and $r\ne0$.  Repeating this replacement
gives weights, independent of $P$, with
\begin{equation}
 \mathcal L(P)=\sum_{x_0,l}\vartheta_{x_0,l}(P)W_{x_0,l},\qquad
 v_p(W_{x_0,l})\geq
 \begin{cases}0,&\text{in a good class},\\-(l+4),&\text{in any class}.
 \end{cases}
 \label{eq:beta-swap}
\end{equation}
This is the swap rule of \cite[Lemma~4.2]{Krisman}.  The order-five
integer zeros are exactly what permits it for a fourth derivative.

Choose a half-integer $c_\rho\equiv r\pmod p$.  In the chart
$x=c_\rho+pu$, the class zeros contribute $5Z_\rho$ powers of $p$
and the class poles cost $\Pi_\rho$ powers.  All distinct scaled
differences are units, since their unscaled integer representatives
are smaller than $p^2$.  Moreover
$(x^2-c_\rho^2)^k=p^k u^k(2c_\rho+pu)^k$.  Extracting a Laurent
coefficient of order $l$ restores $l$ powers of $p$.  Hence
\begin{equation}
 v_p\!\left(\vartheta_{x_0,l}((Y-c_\rho^2)^k)\right)
        \geq\lambda_\rho+l+k.                              \label{eq:beta-jet-valuation}
\end{equation}
In a good class there is also the flat bound $\nu_p$ for every
$p$-integral polynomial $P$: after removing the pole at $x_0$, all
remaining pole differences are units.  The binomial multiplier in
$\vartheta$ is integral and causes no further loss.

Let $E_i=(2i)!\widehat E_i$, which is monic and $p$-integral.  Write
$\Phi_\rho$ for the contribution of class $\rho$ after the swaps.
It depends only on the jets at its squared nodes, so its moment matrix
has rank at most $\Pi_\rho$. Expand each $E_i$ in powers of $Y-c_\rho^2$.
The change of basis is integral at $p$. By Cauchy--Binet, each
$m\times m$ minor is an integral combination of minors in which the
row degrees $k$ are distinct and the column degrees $k'$ are distinct.
By \eqref{eq:beta-swap} and \eqref{eq:beta-jet-valuation}, the entry of
degrees $k,k'$ has valuation at least $\lambda_\rho+1+k+k'$ in a good
class and $\lambda_\rho-4+k+k'$ in a bad class.

For two rows the least possible row degrees are $0,1$, and the same
holds for the columns. Each determinant term therefore gains at least
$(0+1)+(0+1)=2$ powers of $p$ beyond the common entry bounds.
For $m$ rows the gain is at least $2\sum_{k=0}^{m-1}k=m(m-1)$.
Combining this with the flat bound in a good class, we find that every
$m\times m$ minor of $(\Phi_\rho(E_iE_j))$ has valuation at least
\begin{equation}
 g_\rho(m)=
 \begin{cases}
 \max\{m^2+\lambda_\rho m,\nu_p m\},&\rho\text{ good},\\
 m^2+(\lambda_\rho-5)m,&\rho\text{ bad},
 \end{cases}
 \qquad 0\leq m\leq\Pi_\rho.                               \label{eq:beta-class-cost}
\end{equation}
In the bad class the coefficient $-5$ combines the loss of four powers
per entry from the fourth derivative with the linear term in $m(m-1)$.

For an arbitrary integer price $T$ define
\[
 H_\rho(T)=\max_{0\leq m\leq\Pi_\rho}\{Tm-g_\rho(m)\}.
\]
Expanding a determinant over the contributions of its classes and then
using Laplace expansion gives
\begin{equation}
 v_p(\Delta_n)\geq TK-\sum_{\rho\ne0}H_\rho(T)
       -\sum_{i\in I}v_p((2i)!)-\sum_{j\in J}v_p((2j)!)-O(1).
 \label{eq:beta-dual-local}
\end{equation}
Here each term in the expansion allocates a minor size $m_\rho$ to
a class; its cost is at least $Tm_\rho-H_\rho(T)$.  The class of
residue zero has capacity $O(q/\varepsilon)$ and a bounded negative
local cost, which accounts for the $O(1)$.  The constant is uniform
on each of the fixed prime intervals used below.  No optimality of
the price $T$ is assumed.

\subsection{The small odd primes and the prime two}

\begin{lemma}\label{lem:beta-small-primes}
For an odd prime $p$, let $L=\lfloor\log_p(10M)\rfloor$.  Every
entry of $\mathcal H$ has valuation at least $-38L-v_p(Q)$.
Consequently the primes $2<p\leq\varepsilon M$ contribute at least
\begin{equation}
 -38C\varepsilon M^2-o(M^2)=-0.3572M^2-o(M^2)
 \label{eq:beta-small-charge}
\end{equation}
to the right side of \eqref{eq:beta-product-formula}.
\end{lemma}
\begin{proof}
Expand at a pole $x_0$ using $x=x_0+p^L u$.  Count a central zero
difference at level $L$, and truncate every other valuation at $L$.
For integer zeros use the integral representative $2(x_0-m)$;
for half-integer poles and binomial-basis roots the ordinary differences
are already integers.  Their absolute values are bounded respectively
by $3.114M$, $1.114M$ and $5.257M$, all below $10M$.

At every level $p^k$, a block of consecutive factors from the integer
zeros contributes at least the valuation of $(2b+1)!$.  Each pole
block costs at most $v_p((2a_i)!)+L$, one extra factor at each level.
The $2j$ consecutive half-integer factors in $(2j)!\widehat E_j(x^2)$
contribute at least $v_p((2j)!)$, compensating its denominator.
The normalization \eqref{eq:beta-weight} therefore leaves a lower
bound $-34L$ for every Laurent coefficient in the scaled chart.
Returning to a coefficient of order $l$ adds $lL$, and its finite
tail in \eqref{eq:beta-tail-weights} costs at most $(l+4)L+v_p(Q)$.
This proves the entry bound, as in \cite[Lemma~4.8]{Krisman}.

Expanding the determinant multiplies that loss by $K$.  The prime
number theorem gives
$\sum_{p\leq\varepsilon M}\lfloor\log_p(10M)\rfloor\log p
=\varepsilon M+o(M)$; powers of exponent at least two contribute
only $o(M)$.  The fixed common denominator costs at most $K\log Q$,
which is $O(M)$.  This proves \eqref{eq:beta-small-charge}.
\end{proof}

\begin{lemma}\label{lem:beta-two}
The contribution of the prime $2$ satisfies
\begin{equation}
 v_2(\Delta_n)\log2\geq-94\log2\,M^2-o(M^2).
 \label{eq:beta-two-charge}
\end{equation}
\end{lemma}
\begin{proof}
Put $L=\lceil\log_2(10M)\rceil$ and expand at
$x_0=c+\tfrac12$ with $x=x_0+2^L u$.  The binomial basis needs
care even if $x_0$ is one of its zeros.  Vandermonde's identity gives
\begin{equation}
 \widehat E_j((x_0+v)^2)=\binom{c+j+v}{2j}
 =\sum_{l=0}^{2j}\binom{c+j}{2j-l}\binom vl.
 \label{eq:beta-binomial-chart}
\end{equation}
The first factor is integral for every integer $c$, including negative
$c$.  For $l\geq1$ use
$\binom vl=(-1)^{l-1}(v/l)\prod_{1\leq r<l}(1-v/r)$.
Its coefficient of $v^k$, $k\geq1$, has valuation at least
$-k\lfloor\log_2(2j)\rfloor$.  Substituting $v=2^L u$ makes the
whole series integral; $j=0$ is simply the unit polynomial.

Each integer-zero factor has valuation $-1$ at the half-integer pole,
giving $-5(2b+1)$ in total.  In a block of $2a_i$ consecutive pole
differences, the truncated valuation sum is at most
$v_2((2a_i)!)+L$.  This includes the central pole when present.
After removing their constant powers of two all reciprocal series
are integral in the chosen chart.  The factorial normalization
cancels the pole factorials and costs at most a further $5(2b+1)$.
Thus every scaled Laurent coefficient has valuation at least
\[
 -5(4b+2)-34L.
\]
Extracting the coefficient of order $l$ restores $lL$ powers.
The finite-tail denominators in \eqref{eq:beta-tail-weights} are
half-integers, whose reciprocals are $2$-integral; the beta terms
cost only the fixed $v_2(Q)$.  Therefore each entry is bounded below
by $-5(4b+2)-34L-v_2(Q)$.  Multiplying by $K$ gives
$v_2(\Delta_n)\geq-20bK-O(M\log M)$.  Since $b=M$ and
$K/M\longrightarrow C=4.7$, this is \eqref{eq:beta-two-charge}.
\end{proof}

\subsection{From the local bounds to an exact finite certificate}

We explain how the prime intervals in the supplied certificate prove a
limiting bound for all $n$, rather than testing finitely many $n$.
For $x=p/M$ and $v=r/M\in(0,x/2)$, write $\alpha_i=A_i/1000$.
Apart from primes dividing $2M+1$, the data in
\eqref{eq:beta-class-data} have the exact descriptions
\begin{align}
 Z_\rho&=\left\lfloor\frac{1+v}{x}\right\rfloor
           +\left\lfloor\frac{1-v}{x}\right\rfloor+1,\nonumber\\
 \nu_p&=\sum_i\left\lfloor\frac{2\alpha_i}{x}\right\rfloor
               -5\left\lfloor\frac2x\right\rfloor,\nonumber\\
 \Pi_\rho&=\sum_i\#\left\{k\in\mathbb Z:
             \left|\frac v x+\frac12+k\right|<\frac{\alpha_i}{x}\right\}.
 \label{eq:beta-residue-floors}
\end{align}
The node count is the count from the largest block alone.
For $j_0=\lfloor2C/x\rfloor$, the two factorial sums in
\eqref{eq:beta-dual-local} are at most $M\phi(x)+O(1)$, where
\begin{equation}
 \phi(x)=2Cj_0-\frac{xj_0(j_0+1)}2.
 \label{eq:beta-factorial-price}
\end{equation}
This decreasing function comes from summing
$2\sum_{j<N'}\lfloor2j/p\rfloor$.

Partition $(\varepsilon,2C]$ into fixed rational intervals
$(x_-,x_+]$ and partition $[0,x_+/2]$ into residue boxes.  On each
rectangle, extrema of the fractional endpoints in
\eqref{eq:beta-residue-floors} occur at corners.  Their floors give
lower bounds for $Z_\rho,\nu_p,\lambda_\rho$ and upper bounds for
the capacity and number of nodes.  A box is declared good only when
its upper node count is at most one.  Strict endpoints are retained:
for integers $a$ and $b>0$, an integer strictly below $a/b$ is at most
$\lfloor(a-1)/b\rfloor$.  The one-unit corrections in the checker
implement this strict inequality; they do not approximate $1/M$.

These bounds give an upper bound $h_{\rm box}$ for $H_\rho(T)$.
A residue box of width $\ell$ contains at most $M\ell+1$ residues.
For any stored integer price $T$, \eqref{eq:beta-dual-local} therefore
gives, uniformly for primes in the cell,
\begin{equation}
 v_p(\Delta_n)\geq M L_{\rm cell}-O(1),\qquad
 L_{\rm cell}=TC-\sum_{\rm boxes}\ell h_{\rm box}-\phi(x_-).
 \label{eq:beta-cell-bound}
\end{equation}
The number of intervals and boxes is fixed as $n$ varies.  The errors
from their edges, the zero class and $CM-K=10$ sum to $O(M)$ after
weighting by $\log p$.  A prime dividing $2M+1$ can lower $\nu_p$
by five; the exceptional contribution is $O(M\log M)$.  Primes above
$2CM$ have good classes and no factorial loss, and contribute at
worst a lower-order term; no primes above $10M$, other than divisors
of the fixed $Q$, occur in the denominators.

Applying the prime number theorem on each of the finitely many cells
now proves
\begin{equation}
 \liminf_{n\to\infty}\frac1{M^2}
       \sum_{\varepsilon M<p}v_p(\Delta_n)\log p
 \geq\sum_{\rm cells}(x_+-x_-)L_{\rm cell}.
 \label{eq:beta-prime-cell-sum}
\end{equation}
Here and below a prime sum in this subsection is over odd primes.
The exact certificate in \texttt{checks/profile38-arith-r4.json.gz}
has $53\,734$ cells covering $(1/500,47/5]$, using $4\,013\,424$
residue boxes.  Replaying the integer arithmetic gives
\begin{equation}
 \sum_{\rm cells}(x_+-x_-)L_{\rm cell}
       \geq-\frac{153156332850211}{10^{12}}.
 \label{eq:beta-main-odd-certificate}
\end{equation}
The checker recomputes every bound from the profile and saved price;
the search that chose the prices has no role in its validity.

Combining \eqref{eq:beta-small-charge},
\eqref{eq:beta-prime-cell-sum} and
\eqref{eq:beta-main-odd-certificate} gives the following arithmetic
bound for the already chosen nonzero minor.
\begin{proposition}\label{prop:beta-arithmetic}
Under the rationality assumption,
\begin{equation}
 \liminf_{n\to\infty}\frac{\log|\Delta_n|}{M^2}
 \geq P_{\rm odd}-94\log2,\qquad
 P_{\rm odd}=-\frac{153513532850211}{10^{12}}.
 \label{eq:beta-arithmetic-final}
\end{equation}
\end{proposition}

\section{The contour gives a smaller upper bound}
\label{sec:beta-analytic}

The arithmetic estimate used the half-integer binomial basis because its
consecutive factors control prime denominators.  For an upper bound we
want a different basis, with roots placed near the part of a contour
where the rational weight is largest.  A change of basis connects these
two estimates.  It is inexpensive here because our minor omits only ten
rows and ten columns of the full matrix.

We follow the contour and root-distribution argument of
\cite[Proposition~5.1]{Krisman}, adapted from
\cite[Section~2.6]{Davidson}.  The fourth derivative changes the order of
the poles of the integration kernel, but not its exponential decay.
We give the estimates, including the basis change, to specify precisely
what the analytic certificate has to establish.

\subsection{The contour and an envelope inequality}

Let $\Gamma$ consist of the two rays
\[
 x=b+\tfrac12+M(6\pm i)y,\qquad y\geq0,
\]
oriented to enclose the integers $m>b$, and put
\[
 \Theta(x)=\frac1{4!}\frac{d^4}{dx^4}\frac{\pi}{\sin\pi x}.
\]
Its principal part at $m\in\mathbb Z$ is
$(-1)^m(x-m)^{-5}$.  All poles of $R_P$ lie to the left of $\Gamma$.
The residue theorem therefore gives
\begin{equation}
 \mathcal L(P)=\frac1{2\pi i}\int_\Gamma R_P(x)\Theta(x)\,dx.
 \label{eq:beta-contour}
\end{equation}
For completeness, close the rays along vertical lines at half-integer
abscissae tending to infinity.  The kernel is bounded on those lines
and decays exponentially away from the real axis; the degree bound
\eqref{eq:beta-range} makes the added integrals tend to zero.
On either ray,
\begin{equation}
 |\Theta(x)|\leq c_0 e^{-\pi My}.
 \label{eq:beta-kernel-bound}
\end{equation}
Indeed the rays stay at distance at least $1/(2\sqrt{37})$ from the
integers, and the differentiated cosecant has this exponential bound
away from its poles.  The fixed constant $c_0$ has no effect on an
exponent divided by $M^2$.

Use the following functions of the scaled contour parameter:
\begin{align}
 \zeta_y&=1+(6+i)y,& Z_y&=\zeta_y^2,& f(u)&=u(\log u-1),\nonumber\\
 S&=\sum_{i=1}^{34}f(2\alpha_i)-5f(2),&&&\nonumber\\[-6pt]
 G(y)&=S+5\int_{-1}^{1}\log|\zeta_y+x|\,dx
          -\sum_{i=1}^{34}\int_{-\alpha_i}^{\alpha_i}
                                     \log|\zeta_y+x|\,dx.
 \label{eq:beta-potential}
\end{align}
Stirling's formula and comparison of the consecutive logarithmic factors
with their integrals imply, uniformly along the rays,
\begin{equation}
 \log|w(x)|\leq M G(y)+O\bigl(\log M+\log(1+y)\bigr).
 \label{eq:beta-weight-estimate}
\end{equation}
Here the terms proportional to $M\log M$ from $\mathcal N$ and the
products cancel.  The endpoint singularity at $y=0,x=-1$ in the first
integral costs $O(\log M)$.  The denominator factors are uniformly
separated from the contour, since $1-\max_i\alpha_i=0.443$.

Fix $\delta=1/50$ and finitely many centers $\xi_\ell\in\mathbb C$.
For each center define the clipped logarithmic function
\begin{equation}
 \mathcal K_\ell(Z)=\log\max\{|Z-\xi_\ell|,\delta\}
                  +\log\max\{|Z-\overline{\xi_\ell}|,\delta\}.
 \label{eq:beta-clipped-potential}
\end{equation}
The positive radius avoids singularities when a contour point approaches
a center.  For a basis polynomial of degree $j$, write $s=j/M$.
In the scaled variable $Y/M^2$, the fraction $w_\ell(s)$ of its roots is
split equally, up to rounding, between the circles of radius $\delta$
centered at $\xi_\ell$ and its conjugate.

\begin{proposition}\label{prop:beta-contour-bound}
Suppose that $w_\ell(s)\geq0$ and $\sum_\ell w_\ell(s)=1$ for
$0\leq s\leq C$, and that a continuous function $V$ satisfies
\begin{equation}
 G(y)-\pi y+s\sum_\ell w_\ell(s)\mathcal K_\ell(Z_y)\leq V(s)
       \qquad(0\leq s\leq C,\ y\geq0).
 \label{eq:beta-envelope}
\end{equation}
Then every $K\times K$ minor $\Delta_n$ of $\mathcal H$ satisfies,
uniformly in its row and column sets,
\begin{equation}
 \log|\Delta_n|\leq M^2 A(V)+o(M^2),\qquad
 A(V)=\int_0^C V(s)\,ds-2C^2\log(2C)+3C^2.
 \label{eq:beta-analytic-bound}
\end{equation}
\end{proposition}

\begin{proof}
For $0\leq j<N'$ put $m_\ell=\lfloor j w_\ell(s)/2\rfloor$ and
$f_j=j-2\sum_\ell m_\ell$.  The nonnegative integer $f_j$ is bounded
by twice the fixed number of centers.  Set
\begin{align}
 \widetilde E_j(Y)={}&\frac{(Y-M^2)^{f_j}}{(2j)!}
 \prod_{\ell:m_\ell>0}
       \bigl((Y-M^2\xi_\ell)^{m_\ell}-(M^2\delta)^{m_\ell}\bigr)
       \nonumber\\[-2pt]
 &\hspace{35mm}\cdot
       \bigl((Y-M^2\overline{\xi_\ell})^{m_\ell}
                                     -(M^2\delta)^{m_\ell}\bigr).
 \label{eq:beta-root-basis}
\end{align}
An index with $m_\ell=0$ is omitted, so no factor $1-1$ occurs.
This polynomial has degree $j$ and leading coefficient $1/(2j)!$.
The inequality $|u^m-v^m|\leq2\max\{|u|,|v|\}^m$ gives on $\Gamma$
\begin{equation}
 \log|\widetilde E_j(x^2)|
 \leq 2j\log M-\log(2j)!+\sum_\ell m_\ell\mathcal K_\ell(Z_y)
                 +O\bigl(1+y+\log(2+y)\bigr).
 \label{eq:beta-basis-estimate}
\end{equation}
The displacement $x^2/M^2-Z_y=O((1+y)/M)$ costs $O(1+y)$, since
the clipped logarithms have a fixed Lipschitz bound.  The bounded
number of remaining factors and rounding of the $m_\ell$ contribute
only $O(1+\log(2+y))$.

Write $d\nu=(2\pi i)^{-1}w(x)\Theta(x)\,dx$ and
$u_j^2=\int_\Gamma|\widetilde E_j(x^2)|^2|d\nu|$.
Cauchy--Schwarz gives
\[
 |\mathcal L(\widetilde E_i\widetilde E_j)|\leq u_i u_j.
\]
Consequently a $K\times K$ minor in this basis is at most
$K!\prod_{i\in I}u_i\prod_{j\in J}u_j$ in absolute value.
Equations \eqref{eq:beta-kernel-bound},
\eqref{eq:beta-weight-estimate} and
\eqref{eq:beta-basis-estimate} bound the integrand of $u_j^2$ by
\[
 \frac{M^{4j}}{((2j)!)^2}
 \exp\left(M\left[G(y)-\pi y+s\sum_\ell
                 w_\ell(s)\mathcal K_\ell(Z_y)\right]
                        +O(1+y+\log M)\right).
\]
The bracket is bounded by $V(s)$.  It also has a uniformly decreasing
linear tail: as $y\to\infty$ it is
\[
 S-(2\omega/M-4s)\log|\zeta_y|-\pi y+O(1),
 \qquad 2\omega/M-4C=7.158>0.
\]
Thus the unbounded $y$ interval contributes only a polynomial factor
in $M$, even after the error $O(y)$ is included.  We obtain
\begin{equation}
 \log u_j^2\leq 4j\log M-2\log(2j)!+M V(j/M)+O(\log M).
 \label{eq:beta-norm-estimate}
\end{equation}
Summing over $j<N'$ and applying Stirling's formula gives
\[
 M^2\left(\int_0^C V(s)\,ds+
                     \int_0^C(4s-4s\log(2s))\,ds\right)+o(M^2)
       =M^2A(V)+o(M^2).
\]
Each omitted summand has size $O(M\log M)$, and only ten indices
are omitted from each of $I$ and $J$.  Together with
$\log K!=O(M\log M)$, this proves the required estimate for the
root basis.

It remains to return to the arithmetic basis.  Both
$E_j=(2j)!\widehat E_j$ and $e_j=(2j)!\widetilde E_j$ are monic.
After scaling $Y=M^2Z$, all their roots lie in a fixed disc.
Their unitriangular change-of-basis matrix $U$, defined by
$E_i=\sum_{j\leq i}U_{ij}e_j$, and its inverse satisfy
\[
 |U_{ij}|,\ |(U^{-1})_{ij}|
              \leq\exp\bigl(O((i-j)\log M)\bigr)\quad(i>j).
\]
One can see this by bounding elementary symmetric functions of the
roots and solving the triangular system degree by degree.  The same
bound persists under inversion because there are at most
$(N'+1)^{i-j}$ descending index paths.
Jacobi's complementary-minor identity expresses any $K\times K$
minor of $U$ as a signed $10\times10$ minor of $U^{-1}$.
Its absolute value is therefore at most $\exp(O(M\log M))$.
Cauchy--Binet now expresses a minor in the $\widehat E_j$ basis as
a sum of minors in the $\widetilde E_j$ basis with these coefficients.
The factorial ratios cancel except for ten omitted factors on each
side, so they too cost at most $\exp(O(M\log M))$.
There are $\binom{N'}{10}^2$ terms.  All changes are $o(M^2)$ in
the logarithm, proving \eqref{eq:beta-analytic-bound}.
\end{proof}

\subsection{Checking the envelope on the whole contour}

The file \texttt{checks/profile38-envelope.json} supplies twenty rational
centers and twenty-four rows of nonnegative masses with denominator
$10^8$, each summing to one.  Use row $k$ at $s_k=kC/24$ for
$1\leq k\leq24$ and repeat the first row at $s_0=0$.
Between knots interpolate the products $s w_\ell(s)$ linearly.
These products are nonnegative and sum to $s$; for $s>0$ division by
$s$ therefore gives admissible weights.  The left side of
\eqref{eq:beta-envelope} is affine between consecutive knots under
this interpolation.  It suffices to find a rigorous upper bound $V_k$
at each of the twenty-five knots and interpolate those bounds linearly.

Here is the interval computation that produces $V_k$.
For $a<1$ the logarithmic integral in \eqref{eq:beta-potential} is
evaluated using
\[
 \int_{-a}^{a}\log|\zeta_y+x|\,dx
 =\operatorname{Re}\bigl((\zeta_y+a)\log(\zeta_y+a)
                  -(\zeta_y-a)\log(\zeta_y-a)\bigr)-2a.
\]
The same formula holds at $a=1$ by continuity.  To enclose its endpoint
at $y=0$, use
\[
 \operatorname{Re}\bigl((6+i)y\log((6+i)y)\bigr)
       =6y\log y+y\operatorname{Re}\bigl((6+i)\log(6+i)\bigr),
 \qquad 0\log0=0.
\]
On a real interval, $y\log y$ is enclosed by its endpoint values,
including its minimum $-1/e$ whenever the interval may contain $1/e$.
The complex logarithms elsewhere stay in the right half-plane.

The program \texttt{checks/certify\_analytic.py} covers $[0,8]$ by
rational intervals and evaluates the entire expression on each interval
with outward-rounded Arb arithmetic at 120-bit precision.
Adaptive bisection uses a tolerance $1/1000$ to decide where to refine.
Sampled midpoint values only guide this refinement; none is accepted
as an upper bound.  The finite-contour bound is the exact rational
maximum of the upper endpoints for all retained intervals, which still
cover $[0,8]$.

For the unbounded remainder put $r_y=|\zeta_y|$,
$a_* =557/1000$ and
\[
 R=\max\bigl(1,\max_\ell
          (|\operatorname{Re}\xi_\ell|+|\operatorname{Im}\xi_\ell|+\delta)\bigr).
\]
The inequalities $r_y-|x|\leq|\zeta_y+x|\leq r_y+|x|$ and
$\mathcal K_\ell(Z_y)\leq4\log r_y+2R/r_y^2$ show that the
left side of \eqref{eq:beta-envelope}, for $y\geq8$, is at most
\begin{equation}
 S-(2\omega/M-4s)\log r_y+
 \frac{10}{r_y}+\frac{2a_*\sum_i\alpha_i}{r_y-a_*}
                  +\frac{2sR}{r_y^2}-\pi y.
 \label{eq:beta-tail-bound}
\end{equation}
Every positive error term decreases with $y$, while $r_y$ increases
and $2\omega/M-4s>0$.  Hence its value at $8$, with the additional
decay $-\pi(y-8)$, bounds the whole tail.
Take $V_k$ to be the larger of the finite-contour and tail bounds.

The rational outputs in
\texttt{checks/profile38-analytic-certified.json} establish
\begin{equation}
 A(V)\leq A_*:=-\frac{41836778158405175143574699}
                         {188894659314785808547840}
             =-221.4820594196142\ldots.
 \label{eq:beta-certified-analytic}
\end{equation}
Here $\int_0^C V$ is the exact trapezoid sum of the rational $V_k$;
the remaining expression $-2C^2\log(2C)+3C^2$ is bounded by the
same outward arithmetic.  Neither the numerical search for the centers
and masses nor the proposed heights stored with them is used as a proof
of this inequality.

\section{The bounds contradict rationality}
\label{sec:beta-contradiction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that all seventeen stated beta values are rational, and fix a
common denominator $Q$.  For every $n$, the nonvanishing argument gives
a nonzero rational $K\times K$ minor $\Delta_n$.  The arithmetic bound
and the contour bound apply uniformly, so that
\[
 \underbrace{P_{\rm odd}-94\log2}_{\approx\, -218.66937}
 \leq\liminf_{n\to\infty}\frac{\log|\Delta_n|}{M^2}
 \leq\limsup_{n\to\infty}\frac{\log|\Delta_n|}{M^2}
 \leq \underbrace{A_*}_{\approx\, -221.48206}.
\]
The lower bound exceeds the upper bound. In fact,
\begin{equation}
 P_{\rm odd}-94\log2-A_*>2.8126915>0.
 \label{eq:beta-positive-margin}
\end{equation}
This last comparison needs only rational arithmetic: use
\[
 \log2=2\sum_{k=0}^{23}\frac{3^{-2k-1}}{2k+1}+\mathcal R,
 \qquad
 0<\mathcal R\leq\frac{2\,3^{-49}}{49(1-1/9)}.
\]
The strict inequality contradicts the displayed bounds and proves
Theorem~\ref{thm:main}.
\end{proof}

\appendix
\section{A single linear form reaches \texorpdfstring{\(\beta(54)\)}{beta(54)}}\label{sec:single}
The determinant gives the endpoint 38. For comparison one can improve the earlier endpoint 66 using only a small nonzero \emph{number} instead of a small nonzero minor. We give the construction, including the separate argument that prevents the number from vanishing.

\begin{proposition}\label{prop:single}
At least one of \(\beta(6),\beta(8),\ldots,\beta(54)\) is irrational. This follows from one sequence of rational linear forms in these twenty-five values and 1.
\end{proposition}

\subsection*{The form and its coefficients}
Set \(N=156,\ k=109,\ r=k/N,\ S=51\), and let \(n\) be a positive multiple of \(N\). Each interval \(I_j\) contributes one denominator factor \(t+a+\tfrac12\) for each \(a\in I_j\). Define the intervals and the resulting denominator exponents by
\[
 I_j=[jn/N,(1-j/N)n]\cap\Z \quad(0\le j<S),\qquad
 B_a=\#\{j:a\in I_j\}\quad(0\le a\le n).
\]
Use a fivefold zero at each integer of
\(\Lambda=[-(1+r)n-1,rn]\cap\Z\). Define
\[
 R_n(t)=(2t+n+1)\frac{\displaystyle\prod_{v\in\Lambda}(t-v)^5}
 {\displaystyle\prod_{a=0}^n(t+a+\tfrac12)^{B_a}},
 \qquad L_n=\sum_{t=0}^{\infty}(-1)^t R_n^{(4)}(t).
\]
At \(a=n/2\) all 51 intervals contribute a denominator factor. The prefactor \(2t+n+1=2(t+a+\tfrac12)\) cancels one of them. All the other numerator factors have integer roots, so the central pole has order 50. At every other address the pole order is \(B_a\).

Write \(\delta_j=j/N,\ \gamma=\sum_{j=0}^{S-1}(1-2\delta_j)\), and \(G=\gamma-5(1+2r)=68/3\). The denominator degree exceeds the numerator degree by \(Gn+O(1)\), so the derivative series converges absolutely. Let \(c_{a,i}\) be the coefficient of \((t+a+\tfrac12)^{-i}\) in the Laurent expansion of \(R_n\). In particular \(c_{n/2,51}=0\). Reflection about \(-(n+1)/2\) gives \(c_{n-a,i}=(-1)^i c_{a,i}\). Put \(h_a(s)=\sum_{v=0}^{a-1}(-1)^v(2v+1)^{-s}\). Termwise differentiation and summation give
\begin{equation}\label{eq:single-expansion}
 L_n=\sum_{a=0}^n\sum_{i=1}^{B_a}(-1)^a 2^{i+4}(i)_4 c_{a,i}
 \bigl(\beta(i+4)-h_a(i+4)\bigr),\qquad (i)_4=i(i+1)(i+2)(i+3).
\end{equation}
Since \(n\) is even, the coefficients of \(\beta(i+4)\) with odd \(i\) cancel. The even orders \(2,\ldots,50\) give precisely the allowed range.

\subsection*{Clearing denominators}
Let \(D_n\) be a common positive integer denominator for the rational coefficients in~\eqref{eq:single-expansion}, after collecting the constant term. We bound how large \(D_n\) needs to be. The principal saving comes from an isolated pole modulo an odd prime. In the finite sums \(h_a\), put \(v=a-\ell\), where \(1\le\ell\le n\). The sign is then \((-1)^{a+v}=(-1)^\ell\), independent of \(a\), and only the class \(2a+1\equiv2\ell\pmod p\) can give a harmonic denominator divisible by \(p\). The sum over \(a\ge\ell\) consists of principal parts evaluated at \(t=-\ell\). Since \(R_n^{(4)}(-\ell)=0\), it equals minus the sum over \(a<\ell\). If a problematic residue contains only one pole address, one of these two sums omits it. This is the isolated-pole argument of~\cite[\S\S3--4 and Appendix~A]{Fifteen}.

More explicitly, for an odd prime \(\sqrt{8n}<p\le n\), sum the denominator exponents \(B_a\) over the addresses \(a\) in each residue class modulo \(p\), then subtract five times the number of \(v\in\Lambda\) with \(p\mid 2a+1+2v\) for that class. Let \(J\) be the largest resulting count among classes containing at least two pole addresses. At an address in such a class a principal-part coefficient of order \(i\) has \(p\)-valuation at least \(i-J\). Indeed the factors at other addresses of the same residue cost one power per denominator factor, the divisible zero factors supply five powers per zero, and taking the next Taylor coefficient costs at most one power per order. All distances are less than \(p^2\). At isolated addresses the principal parts are \(p\)-integral. A harmonic denominator costs at most \(i+4\) further powers, so \(\max(0,J+4)\) suffices for the whole form. At \(p>n\) all addresses are isolated, and the swap gives integrality.

For smaller odd primes let \(\lambda=\lfloor\log_p(8n+8)\rfloor\). Counting multiples of \(p^e\) on either side of \(a\) in \(I_j\) bounds the sum of valuations of nonzero pole distances by \(|I_j|/(p-1)+O(\lambda+1)\) per block. The absolute zero distances \( |2a+1+2v|\) form two odd lists \(1,3,\ldots,2u-1\) whose lengths add to \(|\Lambda|\). Each has total valuation \(v_p((2u)!/u!)\ge u/(p-1)-O(\lambda+1)\). Taylor extraction and the harmonic correction together cost at most \((S+4)\lambda\) further powers. After subtracting \(Gv_p(n!)\) the remaining charge is \(O(\lambda+1)\); its logarithmic contribution summed over \(p\le\sqrt{8n}\) is \(o(n)\). At 2 the zero factors at a half-integer have valuation \(-1\), the pole distances cost at most \(\gamma n+O(\log n)\), and the denominators in \(h_a\) are odd. Taylor extraction costs \(O(\log n)\). The exponent beyond \(Gv_2(n!)\) is thus at most \(10(1+2r)n+O(\log n)\).

Here are the details needed to reproduce the bound for the large odd primes. Use \(x=n/p\) and let \(y\) denote the residue of the pole address divided by \(p\), reduced modulo 1. Define
\begin{align*}
 J_x&=[0,\min(1,x-1)],&
 N_j(x,y)&=\#\{v\in\Z:\delta_jx\le y+v\le(1-\delta_j)x\},\\
 C(x,y)&=\lfloor y+rx+\tfrac12\rfloor-\lfloor y-(1+r)x+\tfrac12\rfloor .
\end{align*}
Repeated classes can only occur in \(J_x\). To count divisible zeros, choose the least residue \(a_0\) with \(y=a_0/p\) and write \(2a_0+1+2v=(2m+1)p\). For \(v\in\Lambda\) the integers \(m+1\) fill the closed interval
\[
 \left[y-(1+r)x+\tfrac12-\tfrac{1}{2p},\
       y+rx+\tfrac12+\tfrac{1}{2p}\right].
\]
It contains \((y-(1+r)x+\tfrac12,\,y+rx+\tfrac12]\), whose integer count is \(C(x,y)\). This gives the required lower bound for the zeros~\cite[Appendix~A]{Fifteen}. Hence an upper bound for the excess exponent over \(G\lfloor x\rfloor\) is
\[
 e(x)=\max\!\left(0,4+\max_{y\in J_x}
 \left\{\sum_{j=0}^{S-1}N_j(x,y)-5C(x,y)\right\}\right)-G\lfloor x\rfloor .
\]
The prime number theorem gives the normalized charge at most \(\int_1^\infty e(x)x^{-2}\,dx\). For a finite cutoff this follows piecewise: the set of boundary crossings is finite, and a prime at an exceptional endpoint costs \(o(n)\). On the tail each count differs from its interval length by at most one, so \(e(x)\le S+4+5+G\{x\}\); the corresponding prime sum is uniformly \(O(1/X)\) after division by \(n\) for \(x>X\).

To evaluate the integral, sort the points where two of \(\delta_jx,(1-\delta_j)x,-rx-\tfrac12,(1+r)x-\tfrac12\) agree modulo 1, together with the integer values of \(x\). Between successive crossings their cyclic order is constant, and only one endpoint changes at a time as \(y\) varies. A pole endpoint is counted on its interval side. When \(1<x<2\), the value at \(y=0\) is its right limit and the value at \(y=x-1\) its left limit. For \(x>2\) use periodicity at 1. Thus one rational interior sample in each \(x\)-interval and a sweep of its open \(y\)-intervals suffice. To \(X=1600\) this gives 244,249 intervals. Rounding each integral upwards to a multiple of \(2^{-60}\) and adding the tail \((S+4+5+G)/1600=31/600\) gives an odd-prime charge below \(13.159270\). Including 2 gives
\begin{equation}\label{eq:single-den}
 \limsup_n n^{-1}\bigl(\log D_n-G\log(n!)\bigr)
 \le 13.159270+16.617760.
\end{equation}

\subsection*{Size and nonvanishing}
The fivefold zeros remove all terms with \(0\le t\le rn\). Put \(f(v)=v\log v\), with \(f(0)=0\). For \(x\ge r\) the exponential part of the remaining sum is
\[
 \Phi(x)=5\{f(x+1+r)-f(x-r)\}+
 \sum_{j=0}^{S-1}\{f(x+\delta_j)-f(x+1-\delta_j)\}.
\]
Indeed, Stirling's formula for the consecutive products gives
\(\log R_n(t)=-G\log(n!)+n\Phi(t/n)+O(\log(n+t))\) for \(t\ge rn+1\).
The logarithmic derivatives up to fourth order cost \(O((1+\log n)^4)\) in bounding \(|R_n^{(4)}(t)|/R_n(t)\), by summation of reciprocal distances. Since \(x\Phi'(x)\longrightarrow-G\), beyond a fixed \(x_0\) the phase decreases by at least \((G/2)\log(x/x_0)\). The tail is consequently summable with the same exponential upper bound as the maximum on the finite range.

For \(y=N(x-r)>0\), the sign of \(\Phi'(x)\) is the sign of
\[
 (y+N+2k)^5\prod_{j=0}^{S-1}(y+k+j)
   -y^5\prod_{j=0}^{S-1}(y+k+N-j).
\]
Its integer coefficients in increasing order have positive first and negative last coefficient and one sign change. Descartes' rule gives a unique maximum. Rational bisection and rational bounds on the logarithms give \(\max\Phi<-29.8296220662\). Together with~\eqref{eq:single-den}, this gives
\(\limsup_n n^{-1}\log|D_n L_n|<-0.0525\).

To prove nonvanishing under rationality, we use the auxiliary-prime principle of Lai and Sprang~\cite[Lemma~2.3]{LS} in the form of the beta dilation in~\cite[\S5]{Fifteen}. We dilate the pole positions by a large prime. Reduction modulo that prime isolates one fixed finite configuration of poles, whose rational correction can be checked once. Take \(n=Np\) for large odd primes \(p\), put \(z=2t+n+1\), and let \(L=N+2k=374\). Up to a common power of 2 the centered weight is
\[
 F_n(z)=\frac{z\prod_{v\ {\rm odd},\,|v|\le(1+2r)n+1}(z-v)^5}
                  {\prod_{a=0}^n(z-n+2a)^{B_a}} .
\]
The fourth derivative in the centered variable also changes the form by a common power of 2, a unit modulo \(p\). In \(F_{Np}(pz)\) the pole addresses divisible by \(p\) are \(pa\) for \(0\le a\le N\). Their denominator exponents agree with those at scale \(N\). The corresponding zeros have indices \(pv\) for odd \(|v|\le L-1\). Each pole block contains \(N-2j+1\) addresses in residue zero and \(N-2j\) in each nonzero residue. Exactly \(L\) odd zero indices are divisible by \(p\), each with multiplicity five, and the numerator \(z\) contributes one more power of \(p\). All other factors reduce to nonzero constants. It follows that \(p^{A_0}F_{Np}(pz)\), with \(A_0=GN+S-1=3586\), reduces up to a common unit to
\[
 F^*(z)=\frac{z\displaystyle\prod_{v\ {\rm odd},\,|v|\le 373}(z-v)^5}
                  {\displaystyle\prod_{a=0}^N(z-N+2a)^{B_a(N)}} ,
\]
where \(B_a(N)\) denotes the denominator exponent at scale \(N\). The statement holds separately for the principal parts after the selected pole is removed, since each remaining unit denominator has invertible constant term.

Set \(\tau=A_0+4=3590\). At a selected address the order-\(i\) coefficient multiplied by \(p^{A_0-i}\) reduces to that of \(F^*\) times the same unit. At an unselected address each pole block contributes just its width at scale \(N\), and at least \(L\) zero indices occur in its residue. Taylor extraction gives valuation at least \(i-GN\). Thus \(p^\tau\) kills the beta coefficients modulo \(p\); at an unselected address even after the largest harmonic loss \(i+4\) it leaves at least \(S-1\) powers of \(p\). At a selected address,
\[
 p^s h_{pa}(s)\equiv (-1)^{(p-1)/2}h_a(s)\pmod p,
\]
since the surviving indices are \(v=pu+(p-1)/2\), for which \(2v+1=p(2u+1)\) and \((-1)^v=(-1)^u(-1)^{(p-1)/2}\). The outer sign also agrees at the two scales, since \((-1)^{pa}=(-1)^a\). It follows that the scaled rational term is a common unit times the finite rational constant obtained from \(F^*\) by the centered version of~\eqref{eq:single-expansion}. This constant is nonzero: expansion at its 157 possible pole addresses gives residues 4163 modulo 10007 and 1736 modulo 10009. The checker also reconstructs \(F^*\) at three regular points in each field.

If all twenty-five values were rational, choose a common denominator \(Q\). Outside finitely many primes dividing \(Q\) or the numerator or denominator of the finite rational constant, the preceding reduction proves \(L_{Np}\ne0\). Then \(QD_{Np}L_{Np}\) is a nonzero integer tending to zero. This contradiction proves Proposition~\ref{prop:single}.

\section*{Verification}
Independent Codex sessions checked the nonvanishing arguments during preparation. A separate audit of the December 10, 2026 draft checked both written proofs and their exposition. It reproduced the initial nonzero minor, all 53,734 prime intervals, all 25 contour bounds, and the gap in~\eqref{eq:beta-positive-margin}. For Appendix~\ref{sec:single} it reproduced the 244,249 intervals, the negative decay exponent, and the nonzero residues of the rational correction. Both contour calculations use Arb for interval arithmetic. The audit used the cited binary apolarity theorem as a mathematical input.

From the project root, run \texttt{python3 checks/verify.py} with \texttt{python-flint} installed (the recorded run used version 0.9.0). The program rebuilds the initial matrix and checks the local prime bounds on every interval. It certifies the contour bound at 25 values of $s$, integrates the interpolated bound in $s$, and regenerates the single-form certificate. Its data files are in \texttt{checks/}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\texttt{profile38.json} & scaled integer parameters\\
\texttt{seed-certificates.json} & exact initial matrix and minors\\
\texttt{profile38-arith-r4.json.gz} & prime intervals and local bounds\\
\texttt{profile38-envelope.json} & rational centers and masses\\
\texttt{profile38-analytic-certified.json} & certified contour bounds\\
\texttt{profile38-margin.json} & final comparison constants\\
\texttt{single-form-check.json} & denominator, decay, and nonvanishing in Appendix~\ref{sec:single}
\end{tabular}
\end{center}

\end{document}